\RequirePackage{fix-cm}
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=.91in,top=.82in,bottom=.84in]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,microtype}
\usepackage{xcolor}
\definecolor{sourceblue}{RGB}{19,65,125}
\usepackage[colorlinks=true,urlcolor=sourceblue,citecolor=sourceblue,linkcolor=black,
pdfauthor={Eric Dwares},pdftitle={The covering numbers C(2k-1,k,3)}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\PP}{\mathcal P}
\DeclareMathSizes{11}{11}{8}{6}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\begin{center}
{\LARGE The covering numbers $C(2k-1,k,3)$\par}
\medskip
{\large\href{https://orcid.org/0009-0003-5827-8056}{Eric Dwares}\par}
\smallskip
{\small 23 December 2026\quad$\cdot$\quad Version 2.0}
\end{center}
\begin{center}\textbf{Abstract}\end{center}
\vspace{-.6em}
\begin{quotation}
\fontsize{11}{13.2}\selectfont\noindent
We prove that $C(2k-1,k,3)=14$ for $10\le k\le14$, closing five gaps
in the November 2026 La Jolla tables. Our elementary argument gives
$13$ for $7\le k\le9$ and $14$ for every $k\ge10$. The key step is that
for $k\ge7$ a covering of the triples on $2k-1$ points by thirteen
$k$-sets has at most two points of degree six. We give explicit
constructions and describe a separate proof by finite search
formalized in Lean~4.
\end{quotation}

\section{Introduction}
Let $C(v,k,3)$ be the least number of $k$-subsets, called blocks, of a $v$-set
needed to cover all its triples.

\begin{theorem}\label{thm}
For every integer $k\ge7$,
\[
 C(2k-1,k,3)=
 \begin{cases}
 13 & \text{if }7\le k\le9,\\
 14 & \text{if }k\ge10.
 \end{cases}
\]
\end{theorem}

Nosov, Sachkov and Tarakanov~\cite[p.~131, ref.~232]{nst} report that
Todorov and Tonchev~\cite{tt} proved the value $14$ for $k\ge15$
and bounded the answer between $13$ and $14$ for $8\le k\le14$.
Gordon and Stinson~\cite[Table~1.35]{handbook} tabulate the value $13$
for $k=7,8,9$. The La Jolla tables of 10 November 2026~\cite{gordon}
give $[13,14]$ for the five remaining entries
\[
 C(19,10,3),\quad C(21,11,3),\quad C(23,12,3),\quad
 C(25,13,3),\quad C(27,14,3).
\]
Theorem~\ref{thm} rules out thirteen blocks in all five cases.
For an earlier search at $k=10$, see Dai, Li and Toulouse~\cite[Table~2]{dai}.

The general bound of Horsley and Singh~\cite[Theorem~18(a)]{horsley}
also gives $14$ for $k\ge17$. In their notation, take $s=1$, $b_1=6$
and $b_2=3$. Then $a_1=3$, $d=0$, $d'=k-1$, $\alpha=1$ and $\beta=5/(2k)$,
giving
\[
 C(2k-1,k,3)\ge
 \left\lceil\frac{(2k-1)(7-15/k)}{k-3/2}\right\rceil .
\]
The fraction exceeds $13$ precisely when $2k^2-35k+30>0$,
which first occurs at $k=17$ in our range.
For related results on $2k-2$ points see Gardiner~\cite{gardiner}.
For $2k$ points see Zarco~\cite{zarco} and Seleznow~\cite{seleznow}.

\lead{Proof strategy}
The link of $x$ consists of the blocks through $x$ with $x$ removed.
Gippini Requeijo~\cite{links} studies a single link of minimum degree.
We compare three such links on $2k-1$ points, $k\ge7$. In the last case, six rows must cover 36 pairs but can cover at most 30.

We allow repeated blocks and call each block position a \emph{row}.
The degree $d(x)$ counts rows through $x$, and $\lambda(x,y)$ counts
those in which $x$ and $y$ meet.

\begin{lemma}\label{basic}
Every pair meets at least three times and every point has degree at least six.
A point of degree six meets every other point exactly three times.
\end{lemma}
\begin{proof}
Two rows through a pair cover at most $2(k-2)$ of the $2k-3$ possible
third points. As in the Sch\"onheim bound~\cite{schonheim},
$d(x)(k-1)=\sum_{y\ne x}\lambda(x,y)\ge3(2k-2)$,
with equality only if $\lambda(x,y)=3$ for all $y\ne x$.
\end{proof}

\section{Three points of degree six}
Call a point of degree six \emph{low}. We prove the following stronger
restriction on coverings with thirteen rows.

\begin{proposition}\label{prop}
For $k\ge7$, a covering of the triples on $2k-1$ points by thirteen rows of size $k$ has at most two low points.
\end{proposition}

With $b$ rows and $\ell$ low points the degree sum gives $bk\ge7(2k-1)-\ell$. Thirteen rows would force $\ell\ge k-7$, excluding $k\ge10$ by Proposition~\ref{prop}. Twelve would force $\ell\ge2k-7\ge7$. Each low point misses six of the twelve rows, so some row misses at least four low points. Repeating it preserves those four, again contradicting the proposition. Shorter lists can always be extended by repetition.

Suppose, contrary to Proposition~\ref{prop}, that there are at least three
low points. Mark any three of them. Let $h$ count the rows through all three. Then $1\le h\le3$. Each marked pair occurs without the third in $3-h$ rows, and each mark occurs alone among the marks in $6-h-2(3-h)=h$ \emph{private} rows. The $4-h$ rows containing no mark are \emph{residual}.
We exclude $h=3$ and $h=1$ first so that we can use $h=2$ for
\emph{any} triple of low points in the remaining case.

\lead{Three common rows}
If $h=3$, every unmarked point uses at least one common row to meet a marked pair. Using all three leaves only the residual row, giving degree at most four. Exactly $3(k-3)-(2k-4)=k-5$ points therefore use two. Each uses one private row per mark and needs the residual row to reach six, so is low.

Five places in the residual row remain for points using a single common row. For each of these five, its common row must contain all $k-5$ points using two. Otherwise it meets an absent low point separately with each of the three marks and also in the residual row. At most two common rows contain all $k-5>0$ points, and each has only $k-3-(k-5)=2$ places left. Five points cannot fit.

\section{One common row}
Suppose $h=1$. Call the $k-3$ unmarked points on the common row red and the other $k-1$ blue. For distinct marks $i,j,l$ write $X_i$ for the two rows through $j,l$ without $i$, and $S_i$ for the private row of $i$.

A red point cannot use both rows of $X_i$. That would exhaust its meetings with $j,l$, leaving only the common row and $S_i$ to meet $i$. If it skips two pairs, the mark missing from the remaining pair can likewise be met at most twice. A blue point must use each pair to meet its two marks and cannot double two pairs since they share a mark. Let $R_i$ be the reds skipping $X_i$ and $D_i$ the blues doubling it. The $2(k-2)$ unmarked places in $X_i$ equal the number of unmarked points. Hence
\[
 |R_i|=|D_i|=p_i,\qquad \sum_i p_i\le k-3.
\]
Thus at least $(k-1)-\sum_i p_i\ge2$ blues use exactly one row in each of the three pairs.

The three meetings per mark force $R_i$ to use $S_j,S_l$ and $D_i$ to use just $S_i$ among private rows. A point of $R_i$ and one of $D_i$ can meet with $j$ only in $X_l$ and with $l$ only in $X_j$. Thus all $2p_i$ points make the same choices in $X_j,X_l$.

\lead{Every red skips a pair}
Suppose a red $x$ uses one row of each pair. It has no private row, so each blue must use at least two of its three choices to meet $x$ with all three marks. Every other red uses at least one. Indeed, two reds like $x$ each match at least two choices of the same blue using each pair once. For a red in $R_i$, a blue in $D_i$ matches $x$ at least once outside $X_i$, where the red agrees with that blue. Counting unmarked places in the three rows chosen by $x$ now gives
\[
 3(k-2)\ge3+2(k-1)+(k-4)=3k-3,
\]
a contradiction.

For $p_i>0$, take the two rows chosen by $R_i$ in $X_j,X_l$. Each blue uses at least one to meet a member of $R_i$ with $i$, and $D_i$ uses both. Thus $2(k-2)\ge2p_i+(k-1)+p_i$, or $3p_i\le k-3$. This also holds for $p_i=0$. Since $\sum_i p_i=k-3$, equality holds for each $i$. All six classes have size $g=(k-3)/3$, necessarily an integer at least two.

\lead{The six classes}
In $X_i$ the choices of $R_j,D_j$ and $R_l,D_l$ differ, or $5g>k-2$ points would share a row. Restricting the ten nonresidual rows to these six classes gives the following triples, each taken once up to order.
\[
 R_1R_2R_3,\qquad D_iR_jR_l,\qquad D_iR_jD_j
 \quad(i,j,l\text{ distinct}).
\]
Each point in these classes shares its five nonresidual rows with a classmate, so cannot be low. It must use at least two residual rows. Each residual row omits at least $6g-k=3g-3>g$ of these points. No point is omitted twice, so the three rows omit at least $9g-9>4g$ distinct class members.

Assign five distinct classes to residual rows omitting a member, using all three rows. Each row offers at least two classes. Choose distinct classes for the first two rows. If the third offers only those two, switch one earlier choice to a new class and give the freed class to the third. This is possible since at least five classes occur. Assign two more unused classes wherever offered.

In the display every class occurs five times and every pair twice. The pairs $R_i,R_j$ occur in the common row and $S_l$, the pairs $D_i,D_j$ once each in $X_i,X_j$, and $R_i,D_i$ once each in $X_j,X_l$. For $i\ne j$, the pair $R_i,D_j$ occurs in $S_j$ and one row of $X_j$.

Some row receives just one class $P$. Let $\mathcal A,\mathcal B$ be the nonempty groups assigned to the other rows and $Q$ the unassigned class. Then $|\mathcal A|+|\mathcal B|=4$. If all triples $Pab$ with $a\in\mathcal A$, $b\in\mathcal B$ were displayed, fixing $a$ or $b$ would give $|\mathcal B|,|\mathcal A|\le2$. Both groups would have size two, requiring four triples. But of the five triples through $P$, two contain $Q$, leaving only three. Choose a missing $Pab$ and from each class a member omitted by its assigned row. These three points form an uncovered triple.

\section{Two common rows}
The marks were arbitrary. The exclusions of $h=1$ and $h=3$ therefore force every triple of distinct low points to meet exactly twice. Call the marks $A,B,C$, the common rows $L,R$ and the three rows with exactly two marks the \emph{pair rows} $AB,AC,BC$. There are two private rows per mark and two residual rows.

Among the unmarked points let $T$ be those in both $L,R$ and $S$ those in neither. Color points in $L$ alone red and in $R$ alone blue. Put $t=|T|$. Then $|S|=t+2$ and there are $n=k-3-t$ points of each color.

Every member of $S$ uses all three pair rows and one private row per mark. It meets $A,B$ together just once, so cannot be low and needs a residual row. A low colored point would have to meet each marked pair twice. It would use all three pair rows, no private row and both residual rows, meeting each member of $S$ at least four times. This contradicts Lemma~\ref{basic}. Thus every colored point has degree at least seven.

\lead{The case $t=0$}
Here $n=k-3\ge4$. Take two pair rows $P,Q$ with common mark $X$. Each contains $n-1$ colored points. Each colored point uses exactly two of the four rows consisting of $P,Q$ and the two private rows of $X$.

Let $p,q$ be the red counts in $P,Q$ and $a,b$ the red and blue counts in both. Exactly $a+b+2$ colored points use neither, hence both private rows. If $p>q$, the $p-a$ reds in $P$ only and the $n-1-q-b$ blues in $Q$ only are both nonempty groups, since $a\le q$ and $b\le n-1-p$. Each member uses one private row of $X$. Every pair across the groups must meet there with $X$, forcing one private row for both groups. Thus
\[
 (p-a)+(n-1-q-b)+(a+b+2)=n+1+p-q\le k-1=n+2.
\]
By symmetry the red counts in any two pair rows differ by at most one.

A colored point in both and one in neither can meet with $X$ only in $L$ or $R$, so they have the same color. There are always points in neither. Hence any colored overlap is monochromatic. A red overlap puts every blue in exactly one of the two rows, giving $p+q=n-2$. A blue overlap gives $p+q=n$. These cannot both occur, since the two sums share a term and the other terms differ by at most one.

Some overlap exists since $3(n-1)>2n$. Say all overlaps are red, with one on $P,Q$. Every blue occurs once there. A blue on the third pair row would give a blue overlap, so that row has $n-1$ reds. This gives $p,q\ge n-2$, contradicting $p+q=n-2$.

\lead{The case $t>0$}
A member of $T$ needs one further meeting per mark. Using a pair row would leave just one private row for the third mark. With only four nonresidual rows it would be low and meet the marked pair three times together. Thus each member of $T$ uses one private row per mark. A member of $T$ and one of $S$ can meet with each mark only on a private row. They all agree on three choices $U_A,U_B,U_C$. Each member of $S$ therefore uses exactly the following six nonresidual rows.
\[
 \PP=\{AB,AC,BC,U_A,U_B,U_C\}.
\]
For a colored point write $p,u,r$ for its numbers of pair rows, chosen private rows $U_X$, and residual rows. After $L$ or $R$ it needs six meetings with the marks, hence $6-2p$ private rows. Its degree is $7-p+r$, so $p\le r$. To meet a member of $S$ with each mark, its rows in $\PP$ must cover all three marks. Thus $2p+u\ge3$ and $p+u\ge2$.

If $E\in T$ is low, then $t=1$ since members of $T$ share five rows. Each member of $S$ meets $E$ three times in the $U_X$, so uses only the residual row $Z$ missed by $E$. A colored point missing $Z$ meets $E$ exactly $1+u+r=3$ times, giving $p+u\le2$. It cannot meet a member of $S$ three times. This puts all $2(k-4)+3>k$ colored and $S$ points in $Z$.

Each member of $T$ thus has degree at least seven. It has only five nonresidual appearances, so it must use both residual rows.

We have now ruled out low points in $S$, in $T$ and in both color classes.
Thus the three marks are exactly the low points. The total excess above
degree seven at the other $2k-4$ points is
\[
 13k-18-7(2k-4)=10-k,
\]
so $k\le10$.

\lead{A common residual row}
Let $D$ consist of the colored points using just two rows of $\PP$. The pair rows each hold $k-2-|S|=n-1$ colored points and the $U_X$ each hold $k-1-|S|-|T|=n-t$. Counting colored incidences gives
\[
 6n-|D|\le 3(n-1)+3(n-t),\qquad |D|\ge3(t+1)\ge6.
\]
Each point of $D$ meets each member of $S$ just twice outside the residual
rows. Lemma~\ref{basic} forces at least one further meeting in a residual row.

If all members of $D$ use both residual rows, some colored point uses neither.
Otherwise the $2n$ colored points need at least $2n+|D|$ places there, but
at most $2k-2|T|-|S|=2n+4-t$ are available. A point using neither has $p=0$. On the other hand, at most $10-k\le3$ points have degree above seven,
so some member of $D$ has degree seven. For this member $7-p+r=7$,
giving $p=r=2$ and $u=0$. The two colored points share no row of $\PP$ and cannot meet with a member of $S$.

Choose $x\in D$ using just one residual row $Z$. Then $Z$ contains all of $S$. The two rows of $\PP$ through $x$ contain at most $2(n-2)$ other colored points between them. At least $(2n-1)-2(n-2)=3$ of its colored partners thus share neither row. Each must use $Z$ to meet $x$ with a member of $S$. Counting these three, $x$, $S$ and $T$ gives $k\ge4+(t+2)+t\ge8$.

Now $10-k\le2<|S|$, so some $s\in S$ has degree seven. Its only residual row is $Z$, forcing all of $D$ into $Z$. Hence
\[
 10\ge k\ge |D|+|S|+|T|\ge5t+5\ge10.
\]

\lead{The last 36 pairs}
Equality gives $k=10$, $t=1$ and $n=6$. The six colored points in $Z$ are precisely $D$. The other six lie outside $Z$. The point $s$ uses exactly $\PP\cup\{Z\}$. All 36 pairs across the split must meet with $s$ in $\PP$, since one endpoint misses $Z$. Each row in $\PP$ holds five colored points.

Each outside point meets $s$ at least three times by Lemma~\ref{basic}. Since it misses $Z$, all these meetings occur in $\PP$. Thus $p+u\ge3$ and $p\le r\le1$, so $u\ge2$. The six outside points take at least twelve of the fifteen colored places in the three $U_X$. At most three places remain for inside points, each giving at most four pairs. A pair row with $a$ inside points contributes $a(5-a)\le 6$ pairs. Even counting repeated pairs, the six rows supply at most
\[
 3\cdot4+3\cdot6=30<36
\]
crossing pairs. This proves Proposition~\ref{prop}.\hfill$\square$

\section{Constructions}
\lead{The cyclic examples}
For $k=7$ take all translates of the squares $\{0,1,3,4,9,10,12\}$ modulo 13. Translation and multiplication by nonzero squares reduce every pair to $\{0,1\}$ or $\{0,2\}$, since 2 is a nonsquare. The shifts $0,1,4,10$ contain the first pair and together cover all residues. For the second use $1,3,12$.

The hypothesis $k\ge7$ in Proposition~\ref{prop} is necessary. Modulo 11 the translates of $Q=\{0,1,3,4,5,9\}$ cover all triples. Every unordered pair reduces to $\{0,1\}$ since $-1$ is a nonsquare, and shifts $0,7,8$ suffice for that pair. Add the two sets obtained by replacing 5 or 9 in $Q$ by 10. Both new rows meet $Q$ in five points, whereas every nontrivial translate meets $Q$ in three. Thus all thirteen rows are distinct. The four points outside $Q\cup\{10\}$ still have degree six.

\lead{Eight points per row}
We describe Konstantin Katskov's construction~\cite{leaps}. Place two points at each vertex of the complete graph on $v_0,v_1,v_2,w$. Add $H$ and six points $x_i^a$, with $i$ modulo three and $a=0,1$. One row contains the eight vertex points. For each edge $e_i^0=\{v_i,v_{i+1}\}$ or $e_i^1=\{v_i,w\}$ take two rows containing the four endpoint points. Complete them respectively with
\[
 T_i^a=\{H,x_i^0,x_i^1,x_{i+1}^{1-a}\},\qquad
 U_i^a=\{x_i^a,x_{i+1}^a,x_{i+2}^0,x_{i+2}^1\}.
\]
The rows of each edge cover all seven added points between them, settling triples with at least two vertex points. Any two $x$'s with $H$ lie in some $T$. Three $x$'s with a repeated index use a $U$ doubling that index, choosing its bit for the third point. For three different indices two bits agree, again giving a $U$.

For one vertex point and two added points, $x_i^a$ occurs in both rows of its edge. We need only check pairs among $H$ and the $x$'s on nonincident edges. At $w$ these are $H$ and the $x_i^0$, covered in pairs by the $T_i^1$. At $v_i$ they are $H,x_{i-1}^1,x_{i+1}^0,x_{i+1}^1$. Pairs with $H$ use incident $T$'s. The last two use $U_{i-1}^0$, and $x_{i-1}^1$ meets $x_{i+1}^a$ in $U_i^a$.

\lead{Nine points per row}
The La Jolla tables~\cite{gordon} credit F\'elix Rodr\'iguez Mart\'in with a $(17,9,3)$ covering of size thirteen. Up to relabeling we use points 1 through 17 of the doubled example~\cite{double}. Put three points on all of the first seven rows and two points on the three rows of each Fano line.
\[
 \begin{array}{llll}
 B=123&C=145&D=246&E=167\\
 F=347&G=257&H=356&
 \end{array}\qquad
 \begin{pmatrix}E&D&D\\B&F&C\\C&B&G\end{pmatrix}
\]
Label the six remaining rows $U_1,U_2,U_3,V_1,V_2,V_3$. One $H$ point uses just the $U$'s and the other just the $V$'s among these rows. Each cell $(i,j)$ of the array gives one point of its indicated line, using all six except $U_i,V_j$. Double the diagonal cells. This gives two points per line, with row sizes $3+2\cdot3=9$ and $1+12-4=9$.

Any two lines meet, settling triples with an initial universal point or a repeated line. An $H$ point and two cell points share a final row since each cell misses only one of the three available to the $H$ point. Three cells miss all final rows only by selecting one per row and column. The six choices are $EFG,ECB,DBG,DFC,DCC,DBB$. The first four concur at $7,1,2,4$ respectively, and the last two repeat a line. The two $H$ points have degree six, attaining the bound in Proposition~\ref{prop}.

\lead{Fourteen rows for $k\ge10$}
For $10\le k\le13$, Gordon, Kuperberg and Patashnik~\cite[Table~3]{gkp}
give upper bounds of fourteen, crediting Todorov for $k=10,11$.
For $k=14,15$ see the later tables~\cite{handbook,gordon} and
Gordon's errata~\cite{errata}. We use the affine planes of $\mathbb F_2^3$
as in~\cite[Section~3]{gkp}.
Identify the integers $0,\ldots,7$ with the vectors of $\mathbb F_2^3$
by their binary expansions. Index the fourteen rows by pairs $(j,b)$
with $j\ne0$ and $b\in\mathbb F_2$. A cube point $u$ uses the row
$(j,j\cdot u)$ for every $j\ne0$. Thus the list $\mathcal H$ of all
eight cube points contributes four points to each row. For any three
cube points $u,v,w$ there is a nonzero $j$ orthogonal to both $u-v$
and $u-w$. All three then use the row $(j,j\cdot u)$.

For the exceptional points below, $*$ means both bits and a dash neither. The last column lists the Fano lines disjoint from the stars of each point.
\[
\begin{array}{c@{\qquad}ccccccc@{\qquad}c}
\toprule
 &1&2&3&4&5&6&7&\text{Line}\\
\midrule
X&*&*&*&-&-&-&-&\text{none}\\
Y&1&*&-&*&*&0&1&167\\
Z&-&1&*&*&0&*&1&257\\
W&*&-&0&1&*&*&1&347\\
V&0&0&0&*&*&*&-&123\\
\bottomrule
\end{array}
\]
The seven lines $B$ through $H$ in the preceding construction are precisely the triples of distinct nonzero vectors summing to zero. Two cube points agree on the line orthogonal to their difference. For equal labels take any line.

If the line contains a star of an exceptional point, the two cube points meet it there. Otherwise the line appears in the last column. Both the exceptional bits and the common cube bits have even sum on this line. Since the line has odd length, they cannot disagree everywhere.

Any two of $X,Y,Z,W$ share a star. The zeros shared by $X,V$ on $123$ meet every cube point by parity. The triples $XYZ,XYW,XZW,YZW$ occur at $(2,1),(1,1),(3,0),(7,1)$ respectively. These are all the cases needed.

Write $\mathcal H_7$ for $\mathcal H$ with label $7$ removed and
$m\mathcal H$ for $m$ copies of $\mathcal H$. Each occurrence of a label
represents a distinct point. For example, when $k=11$, we take two
copies of the cube, one extra point of each type $3,5,6$ and the two
exceptional points $X,V$. The last column lists all rows of size less
than $k$. Every other row has size $k$.
\[
\begin{array}{cll}
\toprule
 k &\text{Point list}&\text{Short rows and their sizes}\\
\midrule
10&\mathcal H,\mathcal H_7, X,Y,Z,W &(7,0)\text{ has }8\\
11&2\mathcal H,3,5,6,X,V &(4,0),(5,0),(6,0)\text{ have }10,\ (7,1)\text{ has }8\\
12&2\mathcal H,\mathcal H_7 &(j,j\cdot7)\text{ have }11\\
13&3\mathcal H,0 &(j,1)\text{ have }12\\
\bottomrule
\end{array}
\]
Each list has $2k-1$ points. Appending $\mathcal H$ adds eight points and increases every row size by four. The argument allows repeated cube labels, so all triples remain covered with $k$ replaced by $k+4$. The four lists thus suffice for every $k\ge10$. Adding arbitrary missing points to bring each short row to size $k$ preserves coverage and proves Theorem~\ref{thm}.\hfill$\square$

\section{A separate proof in Lean}
Sections~2--4 prove Proposition~\ref{prop} without computation.
The Lean~4.36.0 development~\cite{supplement} proves the same result
by a finite search valid for every $k\ge7$.

Again mark three points of degree six. Fix a mark and label its six
rows. By Lemma~\ref{basic} each other point uses exactly three of these
rows. Two complementary triples of row labels cannot both occur,
since the corresponding points would share no row with the mark.
The search branches on which triple is absent. Lean checks the
branches and the reductions by row permutations.

In the namespace \texttt{TripleCover}, the declarations
\href{https://github.com/edwares/covering-numbers-lean/blob/45320eb881689c2772ac1b77804a7da4e8cf1e23/TripleCoverings/TripleCover/Family.lean\#L28}{\texttt{at\_most\_two\_low}} and
\href{https://github.com/edwares/covering-numbers-lean/blob/45320eb881689c2772ac1b77804a7da4e8cf1e23/TripleCoverings/TripleCover/Family.lean\#L33}{\texttt{exact\_family}}
give Proposition~\ref{prop} and Theorem~\ref{thm}, respectively.
The declaration
\href{https://github.com/edwares/covering-numbers-lean/blob/45320eb881689c2772ac1b77804a7da4e8cf1e23/TripleCoverings/TripleCover/Family.lean\#L47}{\texttt{covering\_triples}}
expresses both bounds directly in terms of finite sets. With the pinned
dependencies installed, run \texttt{bash verify.sh -{}-replay} in the
supplement's \texttt{lean} directory to replay the search proof.

\lead{AI assistance}
Eric Dwares selected the problem and directed the project.
OpenAI ChatGPT and Codex developed the mathematical arguments, wrote
and ran the verification programs, formalized the search proof in Lean
and drafted the manuscript.

\begingroup\small\fontsize{10}{11.6}\selectfont
\setlength{\parskip}{0pt}

\endgroup
\end{document}